\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=14pt,headsep=9pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,57,85}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Conversion rates of perfect four-party stabilizer states},
  pdfauthor={Mohan Kolli}]{hyperref}
\usepackage{orcidlink}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}

\newcommand{\cL}{\mathcal L}
\newcommand{\cC}{\mathcal C}
\newcommand{\tp}{\mathsf T}
\newcommand{\st}{\mathrm{st}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\ve}{\operatorname{vec}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle#1|}
\newcommand{\bk}[2]{\langle#1|#2\rangle}
\newcommand{\nm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\newcommand{\subsect}[1]{\subsection[#1]{\color{ink}#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} Conversion rates of\\[2pt] perfect four-party stabilizer states\par}
\vspace{11pt}
{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small\href{mailto:mohan@atemporalresearch.org}{\texttt{mohan@atemporalresearch.org}}}\\[3pt]
{\small 3 January 2027}
\end{center}

\begin{abstract}
All perfect states of four parties with the same local dimension have the same entropies. How well can they be converted into each other when the parties stay apart? We answer this for stabilizer states of qubits and stabilizer protocols. Such a state is given by a binary matrix, and for each power $h^e$ of an irreducible polynomial we count the elementary divisors of this matrix that are divisible by $h^e$. A state with $M$ qubits per party can be turned exactly into one with $M-k$ qubits per party if and only if none of these counts changes by more than $2k$. This gives the optimal rate between any two of the states as an explicit minimum, and a finite number of copies reaches it exactly. For infinitely many pairs no protocol with local operations and classical communication has a better rate. For all pairs of the same size the best fidelity under local unitaries decays exponentially in the rank distance $\rho$ of the two matrices. For $n$ copies it is exactly $2^{-n\rho}$ whenever the number of elementary divisors that are powers of one polynomial of degree two or four differs by $\rho$. For the smallest pair, in local dimension eight, the best fidelity of one copy is $\frac12$ by a computer-assisted proof, the stabilizer rate is $\frac56$, and no protocol has a rate above $\frac89$.
\end{abstract}

\sect{Introduction}\label{sec:intro}

Four parties share a pure state for which every two of them are maximally entangled with the other two. Such a state is called \emph{perfect}, or absolutely maximally entangled. If two of the parties meet, they can turn it into any other perfect state of the same dimension. If all four stay apart, this is in general impossible, although no entropy shows a difference. We ask how much is lost, in fidelity and in the rate at which many copies of one state can be converted into copies of another.

\paragraph{The states.}
Each party holds $m\ge1$ qubits. A matrix $T$ of size $m$ over the field $\F_2$ is \emph{admissible} if $T$ and $1+T$ are invertible. This needs $m\ge2$. For such a matrix let
\begin{equation}\label{state}
 \ket{A_T}=2^{-m}\sum_{x,y\in\F_2^m}\ket{x,\;y,\;x+y,\;x+Ty}.
\end{equation}
Any two of the four entries determine the other two, so $A_T$ is perfect. It is a stabilizer state. Diao \cite{diao} proved that every perfect four-party stabilizer state of qubits is equivalent under local Clifford unitaries to some $A_T$, and that $A_T$ and $A_U$ are equivalent under local unitaries if and only if $T$ and $U$ are similar. The statement there is for indecomposable states and powers of irreducible polynomials. A direct sum of matrices corresponds to a tensor product of states. So $n$ copies of $A_T$ form the state of the direct sum $T^{\oplus n}$.

For an irreducible polynomial $h\in\F_2[x]$ and $e\ge1$ let $b_{h,e}(T)$ be the number of elementary divisors $h^j$ of $T$ with $j\ge e$. These \emph{counts} determine the similarity class of $T$, and $b_{h,e}(T^{\oplus n})=n\,b_{h,e}(T)$. For example, the companion matrix of $x^3+x+1$ has one count equal to $1$, for $h=x^3+x+1$ and $e=1$, and all others are $0$.

\paragraph{Stabilizer protocols.}
In a \emph{stabilizer protocol} the parties apply Clifford unitaries to their own qubits, measure Pauli operators on them, add qubits in the state $\ket0$ and discard qubits. They may use shared randomness, announce all outcomes, and let every step depend on them. Our main result describes the exact conversions completely.

\begin{theorem}\label{main}
Let $T$ and $S$ be admissible matrices of the sizes $M$ and $M-k$ with $0\le k<M$. The following are equivalent.
\begin{enumerate}
\item[(i)] A stabilizer protocol turns $A_T$ into $A_S$ exactly and with certainty.
\item[(ii)] A stabilizer protocol turns $A_T$ into $A_S$ exactly and with positive probability.
\item[(iii)] $\abs{b_{h,e}(T)-b_{h,e}(S)}\le2k$ for all irreducible $h$ and all $e\ge1$.
\end{enumerate}
\end{theorem}

Since the counts are additive, the theorem contains the asymptotic rates. Consider protocols that turn $n$ copies of $A_T$ into $\lfloor rn\rfloor$ copies of $A_U$ with success probability $P_n$ and fidelity $F_n$ after success. All fidelities in this paper are squared. We call $r$ achievable if $P_nF_n$ is not exponentially small, that is, if $\limsup\frac1n\log_2(P_nF_n)=0$. Let $R_\st(T\to U)$ be the supremum of the achievable $r$ for stabilizer protocols.

\begin{corollary}\label{rate}
Let $T$ and $U$ be admissible of the sizes $m$ and $m'$. Then
\begin{equation}\label{rateformula}
 R_\st(T\to U)=\min_{h,e}\;\min\left\{\frac{2m+b_{h,e}(T)}{2m'+b_{h,e}(U)},\;\frac{2m-b_{h,e}(T)}{2m'-b_{h,e}(U)}\right\}.
\end{equation}
If this number is $p/q$ with positive integers $p$ and $q$, a stabilizer protocol turns $q$ copies of $A_T$ into $p$ copies of $A_U$, exactly and with certainty.
\end{corollary}

Almost all $h$ and $e$ have counts zero and give the value $m/m'$, which is the bound from the entropies. The requirement in the definition of the rate is very weak. On the other hand, for every $r<p/q$ and all large $n$ the protocol, applied to blocks of $q$ copies, gives $\lfloor rn\rfloor$ copies exactly and with certainty. So \eqref{rateformula} also holds for every definition of the rate between these two.

\paragraph{All protocols.}
Every protocol with local operations and classical communication (LOCC), also one that may fail, is a \emph{separable operation}: a map $\sigma\mapsto\sum_bK_b\sigma K_b^*$ with products $K_b=K_1^b\otimes K_2^b\otimes K_3^b\otimes K_4^b$ and $\sum_bK_b^*K_b\le1$. Let $R(T\to U)$ be the rate for all separable operations, defined as above. Clearly $R\ge R_\st$. Let
\[
 c_h=1,\ \tfrac34,\ 1\qquad\text{and}\qquad\kappa_h=\tfrac72,\ 4,\ \tfrac{13}4\qquad\text{for}\quad\deg h=2,\ 3,\ 4 .
\]

\begin{theorem}\label{all}
Let $T$ and $U$ be admissible of the sizes $m$ and $m'$. For every irreducible polynomial $h$ of degree two, three or four,
\[
 R(T\to U)\le\frac{2m+c_h\,b_{h,1}(T)}{2m'+c_h\,b_{h,1}(U)}\qquad\text{and}\qquad R(T\to U)\le\frac{\kappa_hm-c_h\,b_{h,1}(T)}{\kappa_hm'-c_h\,b_{h,1}(U)} .
\]
In particular $R(T\to U)=R_\st(T\to U)$ if the minimum in \eqref{rateformula} is attained by the first fraction for $e=1$ and a polynomial $h$ of degree two or four.
\end{theorem}

So for such pairs \eqref{rateformula} is the exact rate of all LOCC protocols. There are infinitely many of them, and the simplest family is in the following example. Among the $5700$ ordered pairs of different classes of size $8$ there are $563$.

\begin{example}\label{examples}
Let $C$ be the companion matrix of $x^2+x+1$, and let $T$ be that of an irreducible polynomial of degree $2d\ge4$. Then $R(T\to C^{\oplus d})=R_\st(T\to C^{\oplus d})=\frac45$ for every $d$, because the minimum is $\frac{4d}{4d+d}$. Let $Q$ be the companion matrix of an irreducible polynomial of degree four. Table~\ref{table} lists some rates. In the third row the first state has $n(2n+1)$ qubits per party. In the second row the rate $\frac45$ from $Q$ to $C\oplus C$ means that five copies of the first state become four copies of the second one, which are eight copies of the perfect state with two qubits per party. The last two rows have the same size and the same value of $\rho$, which is defined below, but different rates.
\end{example}

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4.4pt}
\begin{tabular}{@{}llccc@{}}
\toprule
$T$ & $U$ & size & $R_\st(T\to U)$ & bounds for $R(T\to U)$\\
\midrule
$x^3+x+1$ & $x^3+x^2+1$ & $3$ & $5/6$ & $5/6\le R\le8/9$\\
$Q$ & $C\oplus C$ & $4$ & $4/5$ & $R=4/5$\\
$n$ blocks of degree $2n{+}1$ & $2n{+}1$ blocks of degree $n$ & $n(2n+1)$ & $2n/(2n+1)$ & equal for $n=2,4$\\
$C\oplus C$ & $Q$ & $4$ & $3/4$ & $3/4\le R\le6/7$\\
$C\oplus C\oplus Q$ & $C^{\oplus4}$ & $8$ & $9/10$ & $R=9/10$\\
$Q\oplus Q$ & $Q'\oplus Q'$ & $8$ & $7/8$ & $7/8\le R\le8/9$\\
\bottomrule
\end{tabular}
\caption{Rates from Corollary~\ref{rate} and Theorem~\ref{all}. Polynomials stand for their companion matrices, $Q'$ belongs to a second irreducible polynomial of degree four, and the blocks are companion matrices of irreducible polynomials, the same one for all blocks of a matrix. In the third row $n\ge2$.}\label{table}
\end{table}

\paragraph{Unitaries and the rank distance.}
For $T$ and $U$ of the same size let $\rho(T,U)$ be the smallest rank of $T-PUP^{-1}$ for invertible $P$. Silva \cite{silva} and Zaballa \cite{zaballa} proved, over every field, that
\begin{equation}\label{rho}
 \rho(T,U)=\max_{h,e}\,\abs{b_{h,e}(T)-b_{h,e}(U)} .
\end{equation}
Let $F(T,U)$ be the largest value of $\abs{\bra{A_U}V_1\otimes V_2\otimes V_3\otimes V_4\ket{A_T}}^2$ for unitaries $V_i$.

\begin{theorem}\label{fidelity}
Let $T$ and $U$ be admissible of the same size $m$, and let $\rho=\rho(T,U)$.
\begin{enumerate}
\item[(a)] $2^{-\rho}\le F(T,U)\le2^{-\rho/3584}$. The best value for Clifford unitaries is $2^{-\rho}$, and it cannot be exceeded if at least one of the four unitaries is a Clifford unitary.
\item[(b)] $F(T^{\oplus n},U^{\oplus n})\le2^{-c_hn\abs{b_{h,1}(T)-b_{h,1}(U)}}$ for every $n\ge1$ and every irreducible $h$ of degree two, three or four. So $F(T^{\oplus n},U^{\oplus n})=2^{-n\rho}$ for all $n$ if the maximum in \eqref{rho} is attained for $e=1$ and a polynomial of degree two or four.
\item[(c)] \emph{(Computer-assisted.)} $F(T,U)=\frac12$ for the two classes of size $m=3$.
\end{enumerate}
Every separable operation from $A_T$ to $A_U$ with success probability $P$ and fidelity $F$ satisfies $PF^3\le F(T,U)$.
\end{theorem}

Part (b) covers all pairs of size four. We do not know a pair with $F(T,U)>2^{-\rho}$. Measurements, however, can do better than unitaries.

\begin{example}\label{measurements}
Let $T=J\oplus J$ for the companion matrix $J$ of $x^5+x^2+1$, and $U=C^{\oplus5}$. Both have size $10$, and $\rho=5$, attained by $h=x^2+x+1$. So unitaries reach exactly $2^{-5}$ by Theorem~\ref{fidelity}(b). By Theorem~\ref{main} a stabilizer protocol turns $A_T$ into the state of $C^{\oplus4}$, because $k=2$ and no count changes by more than $4$. Each party then adds two qubits in the state $\ket0$. The result has fidelity $2^{-4}$ with $A_U$, with certainty.
\end{example}

For $m=m'$ the two theorems also show how the loss of rate depends on $\rho$ in general.

\begin{corollary}\label{order}
Let $T$ and $U$ be admissible of the same size $m$, and let $\rho=\rho(T,U)$. Then
\[
 \frac{3m}{3m+2\rho}\le R_\st(T\to U)\le1-\frac{2\rho}{5m}\qquad\text{and}\qquad R(T\to U)\le1-\frac{\rho}{21504\,m} .
\]
So for LOCC protocols $1-R$ lies between constant multiples of $\rho/m$, and rate one is possible only between equivalent states.
\end{corollary}

\paragraph{Method.}
A stabilizer state of four parties defines four alternating forms on its space of Pauli labels, one for each party. For $A_T$ we form the combination $\omega_1+x^2\omega_2+x\,\omega_4$ with polynomial coefficients. Its rank modulo $h^e$ is $4m-2b_{h,e}(T)$. A stabilizer protocol identifies the forms of two states on a common subspace, and comparing ranks there gives the necessary condition in Theorem~\ref{main}. For the converse we reduce the conversion to one equation for binary matrices. We solve it with two classical theorems: that of S\'a and Thompson on principal submatrices, and that of Silva and Zaballa on perturbations of small rank. For general unitaries we replace one of them by a stabilizer map. This uses the inverse theorem for stabilizer states and loses a constant in the exponent. Where the constant is exact we use an idea of Zhao, the iteration of canonical purifications.

\paragraph{Earlier work.}
Stabilizer states of three parties decompose into GHZ states, EPR pairs and local states \cite{bfg}, so four is the first number of parties with a problem of this kind. That equal entropies do not allow reversible conversion is known from GHZ states and EPR pairs \cite{lpsw,bprst}. Perfect states that are inequivalent under local unitaries or stochastic local operations are constructed in \cite{brame,rather}. Transformations of stabilizer states by local Clifford operations were studied by Englbrecht, Kraft and Kraus \cite{ekk}, who also use the commutation forms of the parties. For perfect states Diao found the classification and the first gap, $F\le1-2^{-34}$, which also holds for filters and for any number of copies \cite{diao}, and later $F\le\frac78$ for unitaries \cite{diao2}. Rudd proved $F<(\frac{31}{32})^2$ for any even number of parties \cite{rudd}. By a preprint without a named author \cite{gap}, nothing is gained over stabilizer protocols if at most two of the four parties use other operations. It also reports a conversion between other stabilizer states in which three such parties gain a little. None of these bounds improves with $\rho$.

The closest work is a preprint of Zhao \cite{zhao} on a family obtained from the state with $m=2$ by changing a phase. It proves exponential decay and rates below one within that family. Our Sections~\ref{sec:unitaries} and~\ref{sec:all} use its methods: the replacement of a local map \cite[Supplement, Section~S11.C]{zhao}, the interpolation inequality \cite[Supplement, Sections~S1 and~S10]{zhao} and the inequality for canonical purifications \cite[Equation~(9)]{zhao}. Together with the inverse theorem \cite{abd} and a rank comparison, the first of them already gives the decay in Theorem~\ref{fidelity}(a) with an unspecified constant. For tensors that agree under every grouping of the parties, but are not perfect, Houlberg \cite{houlberg} and Li \cite{li} found rates below one for exact restriction. Wu and Peng \cite{wp} prove decay of the fidelity for states from abelian codes, and Su \cite{su} studies the cost of preparing multipartite states. Wilker \cite{wilker} bounds stabilizer protocols between networks of EPR pairs by composing Lagrangian relations, as we do in Proposition~\ref{converse}. Sun \cite{sun} relates the same four subspaces to distributed computation. We found no earlier statement of Theorem~\ref{main} or of formula \eqref{rateformula}.

\sect{Labels and ranks}\label{sec:labels}

\paragraph{Labels.}
The Pauli operators on $m$ qubits are, up to phases, $P_v\ket z=(-1)^{\xi\cdot z}\ket{z+g}$ with the \emph{label} $v=(g,\xi)\in\F_2^m\times\F_2^m$. Two of them commute if and only if $\omega(v,w)=g\cdot\eta+f\cdot\xi=0$ for $w=(f,\eta)$. A Clifford unitary acts on labels by a linear map that preserves $\omega$. The labels $w=(w_1,w_2,w_3,w_4)$ of the Pauli operators that fix $A_T$ up to sign form a space $\Lambda_T$ of dimension $4m$. From \eqref{state} we read off, with $w_i=(g_i,\xi_i)$,
\begin{equation}\label{code}
 g_3=g_1+g_2,\quad g_4=g_1+Tg_2,\quad\xi_1=\xi_3+\xi_4,\quad\xi_2=\xi_3+T^\tp\xi_4 .
\end{equation}
So $g_1,g_2,\xi_3,\xi_4$ are coordinates on $\Lambda_T$. Any two of the entries $w_i$ determine $w$ and can be prescribed freely. Let $\omega_i(w,w')=\omega(w_i,w_i')$. These are four alternating forms on $\Lambda_T$, and their sum is zero.

\begin{proposition}[Diao \cite{diao}]\label{normalform}
Every perfect stabilizer state of four parties with $m$ qubits each is equivalent under local Clifford unitaries to $A_T$ for an admissible matrix $T$.
\end{proposition}

\begin{proof}
Let $\Lambda$ be the label space of the state. No nonzero element of $\Lambda$ is supported at two parties, since the state of two parties is maximally mixed. So each projection of $\Lambda$ to two parties is bijective. Take $p$ and $q$ as the entries at parties $1$ and $2$, transported to $V=\F_2^{2m}$ by linear maps such that $\Lambda=\{(p,q,p+q,p+Dq):p,q\in V\}$. Then $D$ and $1+D$ are invertible. Let $B_i$ be the alternating form of party $i$ in these coordinates, as a matrix, and $B=B_4$. Since the sum of the four forms vanishes on $\Lambda$, comparing the terms with $p$ and $q$ gives $B_3=BD$ and $B_1=B(1+D)$, $B_2=BD+D^\tp BD$. As $B_3$ is alternating, $B(v,Dv)=0$ for all $v$ and $D$ is self-adjoint for $B$. It follows that $B(D^iv,D^jv)=0$ for all $i,j$, so every cyclic subspace of $D$ is isotropic. Choose $v$ whose cyclic subspace $Z$ has the largest dimension $d$, and $v'$ with $B(D^iv,v')=0$ for $i<d-1$ and $B(D^{d-1}v,v')=1$. The matrix $B(D^iv,D^jv')$ for $i,j<d$ is triangular with ones on the antidiagonal. So the cyclic subspace $Z'$ of $v'$ also has dimension $d$, and $B$ is nondegenerate on $Z\oplus Z'$. The orthogonal complement is invariant under $D$, and by induction $V=Z_0\oplus Z_0'$ with $D$-invariant subspaces that are isotropic and paired perfectly by $B$. Since $B_i=Bf_i(D)$ for polynomials $f_i$, the same holds for all $B_i$. At party $i$ use a fixed basis of $Z_0$ for the labels of shifts and the $B_i$-dual basis of $Z_0'$ for those of characters. This is a symplectic change of coordinates and is realized by a Clifford unitary. In the new coordinates the elements of $\Lambda$ with $p,q\in Z_0$ are the shifts in \eqref{code} with $T=D|_{Z_0}$, and by orthogonality and dimension the others are the characters. The signs of the stabilizer are corrected by a product of Pauli operators.
\end{proof}

\paragraph{Ranks modulo $h^e$.}
Fix an irreducible polynomial $h\ne x,x+1$ and $e\ge1$, and write $b(T)=b_{h,e}(T)$. Admissible matrices have no elementary divisors that are powers of $x$ or $x+1$, so nothing is lost. For a matrix $Q$ over $\F_2[x]$ let $\mu(Q)$ be the smallest rank, over the field of rational functions, of a polynomial matrix that is congruent to $Q$ modulo $h^e$.

\begin{lemma}\label{mu}
\begin{enumerate}
\item[(a)] $\mu(Q)$ is the number of diagonal entries of the Smith normal form of $Q$ that are not divisible by $h^e$. In particular $\mu(x-X)=n-b(X)$ for a square matrix $X$ of size $n$ over $\F_2$.
\item[(b)] $\mu(AQB)\le\mu(Q)$, with equality if $A$ and $B$ have a left and a right inverse modulo $h^e$.
\item[(c)] $\mu(Q+M)\le\mu(Q)+\rk M$.
\item[(d)] Deleting $c$ rows and $c$ columns of $Q$ lowers $\mu(Q)$ by at most $2c$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $Z$ is congruent to $Q$, then $AZB$ and $Z+M$ are congruent to $AQB$ and $Q+M$. This gives (b) and (c). For (d) replace the remaining block by a congruent matrix and restore the deleted rows and columns. For (a) we may assume by (b) that $Q$ is its Smith form. Deleting the entries divisible by $h^e$ gives the upper bound. Let $d_i$ be the other entries. In a matrix congruent to $Q$ the corresponding square block is $\operatorname{diag}(d_i)\bigl(1+\operatorname{diag}(h^e/d_i)\,Y\bigr)$ with a polynomial matrix $Y$. Each $h^e/d_i$ lies in the maximal ideal of the local ring of fractions with denominator prime to $h$. So the determinant of the second factor is a unit there, and the block has full rank.
\end{proof}

With (c) we get $\abs{b(X)-b(Y)}\le\rk(X-Y)$, the easy half of \eqref{rho}. The next lemma is the link between states and counts.

\begin{lemma}\label{pencil}
Let $W_T=\omega_1+x^2\omega_2+x\,\omega_4$, as a matrix over $\F_2[x]$ in a basis of $\Lambda_T$. Then $\mu(W_T)=4m-2b(T)$.
\end{lemma}

\begin{proof}
By \eqref{code} the forms pair the coordinates $(g_1,g_2)$ with $(\xi_3,\xi_4)$ and vanish on each of the two halves. With $\omega_1$ given by $g_1\cdot(\xi_3+\xi_4)$, $\omega_2$ by $g_2\cdot(\xi_3+T^\tp\xi_4)$ and $\omega_4$ by $(g_1+Tg_2)\cdot\xi_4$, the matrix of the pairing is the first of the matrices
\[
 \begin{pmatrix}1&1+x\\x^2&(x^2+x)T^\tp\end{pmatrix}\quad\longrightarrow\quad
 \begin{pmatrix}1&0\\0&x(1+x)(T^\tp+x)\end{pmatrix}
\]
and row and column operations turn it into the second. The factor $x(1+x)$ is invertible modulo $h^e$, and $T^\tp$ is similar to $T$. So the pairing has $\mu=m+(m-b(T))$ by Lemma~\ref{mu}. In $W_T$ it occurs twice, once transposed.
\end{proof}

\sect{Exact stabilizer conversions}\label{sec:conversions}

\subsection{The condition is necessary}

We call a matrix $K\ne0$ with $2^{M'}$ rows and $2^M$ columns a \emph{stabilizer matrix} if its entries form a multiple of a stabilizer state of $M'+M$ qubits. Products of such matrices are again of this form or zero. Equivalently, there is a space $H$ of pairs $(v',v)$ of labels, of dimension $M'+M$, such that $P_{v'}KP_v$ is a multiple of $K$ for $(v',v)\in H$. Comparing the two orders of two such operators we see that $\omega(v',w')=\omega(v,w)$ for $(v',v)$ and $(w',w)$ in $H$. So $H$ is a Lagrangian subspace for the difference of the two forms. By the stabilizer formalism \cite{gottesman} each operator of a stabilizer protocol, with discarded qubits measured first, is a product of four stabilizer matrices.

\begin{proposition}\label{converse}
Let $T$ and $U$ be admissible of the sizes $M$ and $M'$, put $\kappa=M-M'$, and let $K=K_1\otimes\dots\otimes K_4$ be a product of stabilizer matrices with $\bra{A_U}K\ket{A_T}\ne0$. Let $2^{-s}$ be the fidelity of the normalized vector $K\ket{A_T}$ with $A_U$. Then
\[
 b(T)-b(U)\le2\kappa+s\qquad\text{and}\qquad b(U)-b(T)\le2\kappa+2s .
\]
If all $K_i$ are Clifford unitaries, then $\abs{b(T)-b(U)}\le s$.
\end{proposition}

\begin{proof}
Let $H_i$ be the space of label pairs of $K_i$, and let
\[
 \cL=\{(w',w)\in\Lambda_U\times\Lambda_T:\ (w_i',w_i)\in H_i\text{ for }i=1,\dots,4\}.
\]
For $w\in\Lambda_T$ and $(w_i',w_i)\in H_i$ the vector $K\ket{A_T}$ is an eigenvector of $\bigotimes P_{w_i'}$. These $w'$ form the label space $\Lambda'$ of $K\ket{A_T}$, since the image of a Lagrangian subspace under a Lagrangian relation is Lagrangian. Two stabilizer states that are not orthogonal have fidelity $2^{-s}$, where $s$ is the codimension of the intersection of their label spaces. So the projection of $\cL$ to $\Lambda_U$ has codimension $s$. Let $\nu$ and $\nu'$ be the dimensions of the kernels of the projections of $\cL$ to $\Lambda_U$ and to $\Lambda_T$. Then $\dim\cL=4M'-s+\nu$, and the projection to $\Lambda_T$ has codimension
\[
 r=4M-\dim\cL+\nu'=4\kappa+s-\nu+\nu' .
\]
The forms $\omega_i(w',z')$ and $\omega_i(w,z)$ agree for $(w',w)$ and $(z',z)$ in $\cL$, for every $i$. So $W_U$ and $W_T$ have the same pullback to $\cL$. By Lemma~\ref{mu}(b) and (d) its $\mu$ is at most $\mu(W_U)$ and at least $\mu(W_U)-2s$, and at most $\mu(W_T)$ and at least $\mu(W_T)-2r$. With Lemma~\ref{pencil},
\[
 4M'-2b(U)-2s\le4M-2b(T),\qquad4M-2b(T)-2r\le4M'-2b(U) .
\]
This is $b(T)-b(U)\le2\kappa+s$ and $b(U)-b(T)\le r-2\kappa=2\kappa+s-\nu+\nu'$.

It remains to show $\nu'\le s$. The labels $v'$ with $(v',0)\in H_i$ form an isotropic space of some dimension $\alpha_i$, and the range of $K_i$ lies in a joint eigenspace of the corresponding Pauli operators, which has dimension $2^{M'-\alpha_i}$. An element of $\Lambda_U$ is determined by its entries at parties $1$ and $2$, so $\nu'\le\alpha_1+\alpha_2$. On the other hand parties $1$ and $2$ of $A_U$ are in the maximally mixed state. So the projection onto the ranges of $K_1$ and $K_2$ has expectation at most $2^{-\alpha_1-\alpha_2}$ in $A_U$, and $s\ge\alpha_1+\alpha_2$. For Clifford unitaries $H_i$ is the graph of an invertible map, so $\kappa=\nu=\nu'=0$.
\end{proof}

If a stabilizer protocol reaches $A_S$ exactly with positive probability, some operator has $s=0$. So (ii) implies (iii) in Theorem~\ref{main}.

\subsection{An equation for binary matrices}

\begin{lemma}\label{protocol}
Let $T$ and $S$ be admissible of the sizes $M$ and $n=M-k$. Suppose that there are binary matrices $\alpha,\beta$ with $M$ rows and $n$ columns and $\gamma,\delta$ with $n$ rows and $M$ columns such that
\begin{equation}\label{equation}
 \gamma\alpha=\gamma\beta=\delta\alpha=1\qquad\text{and}\qquad\delta T\beta=S .
\end{equation}
Then a stabilizer protocol, in which each party measures $k$ commuting Pauli operators, turns $A_T$ into $A_S$ exactly and with certainty.
\end{lemma}

\begin{proof}
By \eqref{equation}, $\alpha$ and $\beta$ are injective and $\gamma$ and $\delta$ are surjective. Party $1$ measures to which coset of the image of $\alpha$ its entry $x$ belongs, and party $2$ does the same for $y$ and $\beta$. These are measurements of Pauli operators that are characters. Now $x=\alpha u+a$ and $y=\beta v+b$ with known $a$ and $b$, and the parties replace $x$ and $y$ by $u$ and $v$. Party $3$ completes $\gamma$ to an invertible matrix, replaces its entry $z$ by $(\gamma z,\gamma'z)$ and measures the last $k$ qubits in the Hadamard basis. This multiplies each term by a sign that depends linearly on $z$. Party $4$ does the same with $\delta$. The remaining state is
\[
 2^{-n}\sum_{u,v}\pm\ket{u,\;v,\;\gamma(\alpha u+\beta v)+a',\;\delta(\alpha u+T\beta v)+b'}=2^{-n}\sum_{u,v}\pm\ket{u,\;v,\;u+v+a',\;u+Sv+b'}
\]
with known vectors $a'=\gamma(a+b)$ and $b'=\delta(a+Tb)$. Up to a global sign, the sign is a known character of $(u,v)$. Parties $3$ and $4$ correct the shifts and parties $1$ and $2$ the character by Pauli operators.
\end{proof}

This is the standard way to carry out linear maps on a superposition by local measurements, as in quantum network coding \cite{klnr}.

\begin{lemma}\label{solve}
Let $S$ and $S_0$ be invertible matrices of size $n=M-k$ such that $S_0$ is a principal submatrix of a matrix similar to $T$ and $\rk(S-S_0)\le k$. Then \eqref{equation} has a solution for a matrix similar to $T$ in place of $T$.
\end{lemma}

\begin{proof}
We may assume that $S_0$ is the leading block of $T$. Let $\beta_0=\binom10$ and $\delta_0=(1\;0)$, so $\delta_0\beta_0=1$ and $\delta_0T\beta_0=S_0$. Let $E=SS_0^{-1}$. This is an invertible matrix, and $\rk(1+E)\le k$. The kernel of $\delta_0$ has dimension $k$. So there is a matrix $\iota$ with $\delta_0\iota=0$ that is injective on the image of $1+E$. Put
\[
 \beta=\beta_0,\qquad\delta=E\delta_0,\qquad\alpha=\bigl(\beta_0+\iota(1+E)\bigr)E^{-1}.
\]
Then $\delta T\beta=ES_0=S$ and $\delta\alpha=E\,E^{-1}=1$. A matrix $\gamma$ with $\gamma\alpha=\gamma\beta=1$ exists if $\alpha u=(\alpha+\beta)v$ implies $u=0$. Here $\alpha+\beta=(\beta_0+\iota)(1+E)E^{-1}$. Applying $\delta_0$ to $\alpha u=(\alpha+\beta)v$ we get $E^{-1}u=(1+E)E^{-1}v$. What remains is $\iota(1+E)E^{-1}u=\iota(1+E)E^{-1}v$, so $(1+E)E^{-1}u=(1+E)E^{-1}v=E^{-1}u$. Hence $u=E\,E^{-1}u=0$.
\end{proof}

\subsection{The condition is sufficient}

It remains to find $S_0$. Two classical theorems, valid over every field, translate the two conditions of Lemma~\ref{solve} into counts.
\begin{itemize}
\item (S\'a \cite{sa}, Thompson \cite{thompson}) A matrix $S_0$ of size $M-k$ is similar to a principal submatrix of a matrix similar to $T$ if and only if $t_i\mid s_i\mid t_{i+2k}$ for $1\le i\le M-k$. Here $t_1\mid\dots\mid t_M$ and $s_1\mid\dots\mid s_{M-k}$ are the invariant factors of $T$ and $S_0$, including those equal to $1$, and $t_j=0$ for $j>M$.
\item (Silva \cite{silva}, Zaballa \cite{zaballa}) For matrices of equal size there are similar ones that differ by a matrix of rank at most $k$ if and only if all counts differ by at most $k$.
\end{itemize}
The number of invariant factors divisible by $h^e$ is $b_{h,e}$, and these are the last ones in the list. So $t_i\mid s_i$ for all $i$ means $b_{h,e}(S_0)\ge b_{h,e}(T)-k$ for all $h$ and $e$, and $s_i\mid t_{i+2k}$ means $b_{h,e}(S_0)\le b_{h,e}(T)+k$. Both conditions have the same form, and $S_0$ has to lie halfway between $T$ and $S$.

\begin{proof}[Proof of Theorem~\ref{main}]
We have shown that (ii) implies (iii), and (i) implies (ii). Assume (iii). If $k=0$, then $T$ and $S$ are similar, and a relabelling of the basis at each party turns $A_T$ into $A_S$. Let $k\ge1$ and
\[
 l_{h,e}=\max\{b_{h,e}(T),\,b_{h,e}(S),\,k\}-k .
\]
For fixed $h$ these numbers do not increase with $e$, so they are the counts of some matrix. By (iii), $\abs{l_{h,e}-b_{h,e}(T)}\le k$ and $\abs{l_{h,e}-b_{h,e}(S)}\le k$. We claim that its size $\sum\deg(h)\,l_{h,e}$ is at most $M-k$. Let $\bar b=\frac12(b_{h,e}(T)+b_{h,e}(S))$ and $\theta_{h,e}=\frac12(b_{h,e}(T)-b_{h,e}(S))$, so $\abs{\theta_{h,e}}\le k$. If the larger count is at least $k$, then $\bar b-l_{h,e}=k-\abs{\theta_{h,e}}$. Otherwise $\bar b-l_{h,e}=\bar b\ge\abs{\theta_{h,e}}$. In both cases $\bar b-l_{h,e}$ is at least the distance of $\theta_{h,e}$ from the set $k\mathbb Z$. This distance is subadditive, and $\sum\deg(h)\,\theta_{h,e}=\frac12(M-(M-k))=\frac k2$. Therefore
\[
 \sum_{h,e}\deg(h)\,(\bar b-l_{h,e})\ge\frac k2,\qquad\sum_{h,e}\deg(h)\,l_{h,e}\le\frac{M+(M-k)}2-\frac k2=M-k .
\]
Let $S_0$ be the direct sum of a matrix with the counts $l_{h,e}$ and, if the size is still $j$ short of $M-k$, one Jordan block of size $j$ with eigenvalue $1$. The block has counts at most $1\le k$ for the polynomial $x+1$, where $T$ and $S$ have none. So all counts of $S_0$ differ from those of $T$ and from those of $S$ by at most $k$. The matrix $S_0$ is invertible. By the two theorems we can replace $T$ and $S$ by similar matrices such that $S_0$ is the leading block of $T$ and $\rk(S-S_0)\le k$. Lemmas~\ref{solve} and~\ref{protocol} give the protocol.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{rate}]
Let $r$ be achievable, put $n'=\lfloor rn\rfloor$, and consider $T^{\oplus n}$ and $U^{\oplus n'}$. The number $P_nF_n$ is the sum of the contributions of the operators of the protocol, which have total probability $P_n\le1$. So some operator has fidelity $2^{-s_n}\ge P_nF_n$, and $s_n/n\to0$ along a subsequence. Proposition~\ref{converse} gives $\abs{n\,b(T)-n'\,b(U)}\le2(nm-n'm')+2s_n$. Divided by $n$ this is $\abs{b(T)-r\,b(U)}\le2(m-rm')$ in the limit. Solving for $r$ we get $r\le\frac{2m\pm b(T)}{2m'\pm b(U)}$. The denominators are positive because $b(U)\le m'/2$. Conversely, let $r=p/q$ be the minimum. Then $\abs{q\,b_{h,e}(T)-p\,b_{h,e}(U)}\le2(qm-pm')$ for all $h$ and $e$, and Theorem~\ref{main} applies to $T^{\oplus q}$ and $U^{\oplus p}$. For the rate it is enough to use multiples of $q$ copies.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{order} for $R_\st$]
Let $m=m'$, and let $b$ and $b'$ be the counts of $T$ and $U$ for some $h$ and $e$, and $\delta=\abs{b-b'}$. All counts are at most $m/2$. If $b'\ge b$, the first fraction in \eqref{rateformula} is $1-\frac\delta{2m+b'}$ with $2m+b'\ge2m+\delta$, and the second is at least $1$. If $b>b'$, the second fraction is $1-\frac\delta{2m-b'}$ and the first exceeds $1$. Here $b'\le\frac m2-\delta$, so $2m-b'\ge\frac32m+\delta$. In both cases the fractions are at least $1-\frac{2\delta}{3m+2\delta}=\frac{3m}{3m+2\delta}\ge\frac{3m}{3m+2\rho}$. For $\delta=\rho$ one of them is at most $1-\rho/(\frac52m)$.
\end{proof}

\sect{Local unitaries}\label{sec:unitaries}

In this section $T$ and $U$ have the same size $m$, $N=2^m$ and $\rho=\rho(T,U)$. Let $\nm\cdot_2$ be the Hilbert--Schmidt norm. A unitary matrix of size $N$ has $\nm V_2^2=N$.

\begin{proposition}\label{clifford}
The best value of $\abs{\bra{A_U}V_1\otimes\dots\otimes V_4\ket{A_T}}^2$ for Clifford unitaries is $2^{-\rho}$.
\end{proposition}

\begin{proof}
Proposition~\ref{converse} and \eqref{rho} give the upper bound. For the lower bound we may assume $U=T+\sum_{l=1}^\rho u_lf_l^\tp$ with linearly independent $f_l$. Let $Z_l\ket y=(-1)^{f_l\cdot y}\ket y$ at party $2$, and let $X_l$ be the shift by $u_l$ at party $4$. These operators commute, and $G_l=\frac12(1+Z_l)+\frac12(1-Z_l)X_l$ adds $(f_l\cdot y)u_l$ to the last entry. So $\ket{A_U}=\prod G_l\ket{A_T}$. Checking the four pairs of eigenvalues we see that
\[
 G_l=e^{i\pi/4}\,e^{-i\pi Z_l/4}\,e^{-i\pi X_l/4}\,\tfrac1{\sqrt2}(1+iZ_lX_l).
\]
Let $V$ be the product of the local Clifford unitaries $e^{-i\pi Z_l/4}$ and $e^{-i\pi X_l/4}$. Up to a phase $\bra{A_T}V^*\ket{A_U}$ is $2^{-\rho/2}\bra{A_T}\prod(1+iZ_lX_l)\ket{A_T}$. In the expansion every term but $1$ is a Pauli operator on parties $2$ and $4$ that is nontrivial at party $2$. Its expectation is zero.
\end{proof}

\begin{proposition}\label{oneclifford}
Let $K_1,\dots,K_4$ be matrices of size $N$. If one of them is a Clifford unitary and $\nm{K_i}_2^2\le N$ for the others, then $\abs{\bra{A_U}K_1\otimes\dots\otimes K_4\ket{A_T}}^2\le2^{-\rho}$.
\end{proposition}

We first write the overlap in terms of the numbers $c_i(v',v)=\frac1N\abs{\tr(P_{v'}K_iP_vK_i^*)}$.

\begin{lemma}\label{overlap}
If $\nm{K_1}_2^2\le N$, then
\[
 \abs{\bra{A_U}K_1\otimes\dots\otimes K_4\ket{A_T}}^2\le\frac1{N^2}\sum_{w',w}c_2(w_2',w_2)\,c_3(w_3',w_3)\,c_4(w_4',w_4),
\]
where $w'$ and $w$ run through the elements of $\Lambda_U$ and $\Lambda_T$ that are trivial at party $1$.
\end{lemma}

\begin{proof}
The overlap is $\sum_{ij}(K_1)_{ij}G_{ij}$ with $G_{ij}=\bra{A_U}\bigl(\ket i\bra j\otimes K_2\otimes K_3\otimes K_4\bigr)\ket{A_T}$. By the Cauchy--Schwarz inequality its square is at most $N\nm G_2^2$. With $K'=K_2\otimes K_3\otimes K_4$ and the reduced states $\sigma_U$ and $\sigma_T$ of parties $2$, $3$, $4$ we have $\nm G_2^2=\tr(\sigma_UK'\sigma_TK'^*)$. Each of $\sigma_U$ and $\sigma_T$ is $N^{-3}$ times the sum of the stabilizer elements that are trivial at party $1$. Expanding both gives $N^{-6}\cdot N^3$ times the sum in the lemma as an upper bound for $\nm G_2^2$.
\end{proof}

We also need the following uncertainty relation. If $f$ is a unit vector and the form $\omega$ has rank $2r$ on a space $H$ of labels, then
\begin{equation}\label{uncertainty}
 \sum_{v\in H}\abs{\bra fP_v\ket f}^2\le2^{-r}\abs H .
\end{equation}
It is \cite[Fact~2.5]{abd}: up to a Clifford unitary $H$ consists of all Pauli operators on $r$ qubits times characters of other qubits, and for a fixed character the sum over the first factor is at most $2^r$.

\begin{proof}[Proof of Proposition~\ref{oneclifford}]
Suppose first that $K_3$ is the Clifford unitary, and let $\phi$ be its action on labels. Then $c_3(v',v)=1$ if $v'=\phi v$, and $c_3(v',v)=0$ otherwise. By \eqref{code} the elements of $\Lambda_T$ that are trivial at party $1$ are
\[
 w=(0,\;v+\hat T_2v,\;v,\;\hat T_4v)\quad\text{for}\quad v=(g,\xi),\quad\hat T_2v=(0,T^\tp\xi),\quad\hat T_4v=(Tg,\xi).
\]
So with $p_T=1+\hat T_2$ and $q_T=\hat T_4$ Lemma~\ref{overlap} bounds the squared overlap by
\[
 \frac1{N^2}\sum_vc_2(p_U\phi v,p_Tv)\,c_4(q_U\phi v,q_Tv)\le\frac1{N^2}\Bigl(\sum_vc_2(p_U\phi v,p_Tv)^2\Bigr)^{1/2}\Bigl(\sum_vc_4(q_U\phi v,q_Tv)^2\Bigr)^{1/2}.
\]
Up to transposition at the second half, $c_i(v',v)$ is the absolute value of the expectation of a Pauli operator in the vector $\ve(K_i)/\sqrt N$ of norm at most one. So \eqref{uncertainty} applies to both sums. Let $T_1=T\oplus T^\tp$ and $v'=(g',\xi')$. Then
\[
 \omega(q_Tv,q_Tv')=Tg\cdot\xi'+Tg'\cdot\xi=\omega(T_1v,v')\quad\text{and}\quad\omega(p_Tv,p_Tv')=\omega(v,v')+\omega(T_1v,v') .
\]
Since $\phi$ preserves $\omega$, the form on the labels $(p_U\phi v,p_Tv)$ and that on the labels $(q_U\phi v,q_Tv)$ are both $\omega\bigl((\phi^{-1}U_1\phi+T_1)v,v'\bigr)$. Its rank $2r$ is at least $\abs{b(T_1)-b(U_1)}=2\abs{b(T)-b(U)}$ for all $h$ and $e$, so $r\ge\rho$. Each of the two sums is at most $2^{-r}N^2$, which proves the bound.

If the Clifford unitary is at another party, permute the parties such that it comes third. The permuted states are perfect stabilizer states, so by Proposition~\ref{normalform} they are equivalent under local Clifford unitaries to $A_{T'}$ and $A_{U'}$ for admissible $T'$ and $U'$. The best value for Clifford unitaries does not depend on the order of the parties, so $\rho(T',U')=\rho(T,U)$ by Proposition~\ref{clifford}. The Clifford unitaries that enter change neither the norms nor the property of being Clifford.
\end{proof}

For general unitaries we replace one of them by a stabilizer matrix. The stabilizer fidelity of a unit vector $f$ of $n$ qubits is its largest squared overlap with a stabilizer state. Let $M_4(f)=2^{-n}\sum_v\abs{\bra fP_v\ket f}^4$. By the inverse theorem for stabilizer states, due to Arunachalam, Bravyi and Dutt \cite{abd} after \cite{ad}, the stabilizer fidelity is bounded below by a power of $M_4(f)$. We use the explicit exponent of Bao, van Dordrecht and Helsen: by \cite[Proposition~12 and Theorem~22]{bdh} there is an absolute constant $C>0$ such that the stabilizer fidelity is at least $C\,M_4(f)^{224}$.

\begin{proof}[Proof of Theorem~\ref{fidelity}(a)]
Propositions~\ref{clifford} and~\ref{oneclifford} give all statements except the upper bound for general unitaries. Let $V_1,\dots,V_4$ be optimal, and let $a>0$ be the absolute value of the overlap, so $a^2=F(T,U)$.

\emph{Step 1.} Since every single party of $A_T$ and of $A_U$ is maximally mixed, the overlap as a function of $V_3$ has the form $\frac1N\tr(L^*V_3)$ with a matrix $L$ of operator norm at most one. Replace $V_3$ by $L$. By the Cauchy--Schwarz inequality the new overlap is $\frac1N\nm L_2^2\ge\frac1{N^2}\abs{\tr(L^*V_3)}^2=a^2$.

\emph{Step 2.} Apply Lemma~\ref{overlap} to $V_1,V_2,L,V_4$. All four have $\nm\cdot_2^2\le N$. For fixed $w$ the entries $w_i'$ run through all labels, each once, and $\sum_{v'}c_i(v',v)^2=\frac1N\nm{K_iP_vK_i^*}_2^2\le1$ for matrices $K_i$ of norm at most one. So the sum over $w'$ is at most $\max_{v'}c_3(v',w_3)$, and
\[
 a^4\le\frac1{N^2}\sum_v\max_{v'}c_3(v',v)\le\Bigl(\frac1{N^2}\sum_{v,v'}c_3(v',v)^4\Bigr)^{1/4}.
\]
The last bracket is $M_4(f)$ for the vector $f=\ve(L)/\sqrt N$, whose norm is at most one. Hence $M_4(f)\ge a^{16}$.

\emph{Step 3.} By the inverse theorem there is a stabilizer state $g$ with $\abs{\bk gf}^2\ge C\,a^{16\cdot224}$. Indeed, $M_4$ scales with the eighth power of the norm, so the bound for $f/\nm f$ implies the one for $f$. The state $g$ has the form $\ve(V)/\sqrt R$ with a stabilizer matrix $V$ of some rank $R$. It is a partial isometry, since the reduced states of a stabilizer state are multiples of projections. From $\abs{\tr(V^*L)}\le R$ we get $\abs{\bk gf}\le\sqrt{R/N}$. Therefore the overlap with $V$ at party $3$ has the absolute value
\[
 \tfrac1N\abs{\tr(L^*V)}=\sqrt{R/N}\,\abs{\bk gf}\ge\abs{\bk gf}^2 .
\]
Let $\Pi=V^*V$. This is the projection onto a joint eigenspace of commuting Pauli operators, and it is the mean of a group of Pauli operators with signs. Let $I$ and $I'$ be the isotropic label spaces that belong to $\Pi$ and $VV^*$. The label space of $V$ gives a symplectic isomorphism $I^\perp/I\to I'^\perp/I'$. It lifts to an isometry $I^\perp\to I'^\perp$ that maps $I$ to $I'$, and by Witt's theorem this extends to a symplectic map of $\F_2^{2m}$. So $V=W\Pi$ up to a phase with a Clifford unitary $W$, after a correction by a Pauli operator. Hence $V$ is a mean of Clifford unitaries, and by Proposition~\ref{oneclifford} the overlap is at most $2^{-\rho/2}$. Together,
\[
 C\,F(T,U)^{1792}\le2^{-\rho/2},\qquad F(T,U)\le C'\,2^{-\rho/3584}.
\]
Apply this to $T^{\oplus n}$ and $U^{\oplus n}$. As $F(T,U)^n\le F(T^{\oplus n},U^{\oplus n})$ and $\rho(T^{\oplus n},U^{\oplus n})=n\rho$, the constant disappears for $n\to\infty$.
\end{proof}

The proof gives the exponent $1/(16\,\tau)$ if the stabilizer fidelity is at least a constant times $M_4(f)^\tau$. Any progress on the inverse theorem improves it.

\sect{All protocols}\label{sec:all}

\subsection{From unitaries to separable operations}

Let $X$ and $Y$ be unit vectors of $s$ registers each, whose dimensions may differ. Let $\eta(X,Y)$ be the largest value of $\abs{\bra YV_1\otimes\dots\otimes V_s\ket X}$ for matrices $V_i$ of norm at most one from the $i$-th register of $X$ to that of $Y$. For equal dimensions the maximum is attained by unitaries, since the overlap is linear in each $V_i$ and every matrix of norm at most one is a mean of unitaries. So $F(T,U)=\eta(A_T,A_U)^2$. The following inequality is due to Zhao \cite[Supplement, Sections~S1 and~S10]{zhao}.

\begin{proposition}\label{interpolation}
Let $T$ and $U$ be admissible of the sizes $M$ and $M'$. Every separable operation with success probability $P$ and fidelity $F$ for $A_T$ and $A_U$ satisfies
\[
 PF^3\le2^{4(M-M')}\,\eta(A_T,A_U)^2 .
\]
\end{proposition}

\begin{proof}
Let $N=2^M$ and $N'=2^{M'}$. We first show for a product $K=K_1\otimes\dots\otimes K_4$ that
\begin{equation}\label{sixth}
 \abs{\bra{A_U}K\ket{A_T}}^6\le\eta(A_T,A_U)^2\;\prod_{i=1}^4\frac{\nm{K_i}_2^2}{N'}\;\nm{KA_T}^4 .
\end{equation}
Both sides have degree six in each $K_i$, so let $\nm{K_i}_2^2=N'$. Write $K_i=\sqrt{N'}D_iW_i$ with $D_i\ge0$, $\tr D_i^2=1$ and $\nm{W_i}\le1$, and let
\[
 \varphi(z)=N'^{\,2z}\bra{A_U}D_1^zW_1\otimes\dots\otimes D_4^zW_4\ket{A_T},
\]
where $D_i^z$ vanishes on the kernel of $D_i$. Then $\varphi(1)=\bra{A_U}K\ket{A_T}$, and $\abs{\varphi(z)}\le\eta(A_T,A_U)$ for $\operatorname{Re}z=0$. For $\operatorname{Re}z=\frac32$ the Cauchy--Schwarz inequality gives
\[
 \abs{\varphi(z)}^2\le N'^{\,2}\,\bra{A_U}D_1\otimes D_2\otimes D_3\otimes D_4\ket{A_U}\,\nm{KA_T}^2\le\nm{KA_T}^2 .
\]
For the second step apply the Cauchy--Schwarz inequality once more, to $D_1\otimes D_2$ and $D_3\otimes D_4$, and use that parties $1,2$ and parties $3,4$ of $A_U$ are maximally mixed and $\tr D_i^2=1$. By the three lines theorem $\abs{\varphi(1)}\le\eta(A_T,A_U)^{1/3}\nm{KA_T}^{2/3}$, which is \eqref{sixth}.

For an operation with the operators $K_b$ let $a_b=\abs{\bra{A_U}K_b\ket{A_T}}^2$, $p_b=\nm{K_bA_T}^2$ and $w_b=\prod_i\nm{K_i^b}_2^2/N'$. Then $PF=\sum a_b$ and $P=\sum p_b$, and the trace of $\sum K_b^*K_b\le1$ gives $\sum w_b\le(N/N')^4$. By \eqref{sixth}, $a_b\le\eta^{2/3}w_b^{1/3}p_b^{2/3}$. H\"older's inequality gives $PF\le\eta^{2/3}(N/N')^{4/3}P^{2/3}$.
\end{proof}

For $M=M'$ this is the last statement of Theorem~\ref{fidelity}.

\begin{proof}[Proof of Corollary~\ref{order} for $R$]
Let $n'=\lfloor rn\rfloor\le n$ and $\Delta=m(n-n')$. Let $V_i$ be optimal for $\eta=\eta(A_{T^{\oplus n}},A_{U^{\oplus n'}})$, and let each party add $\Delta$ qubits in the state $\ket0$. The overlap of the result with $A_{U^{\oplus n}}$ is $\eta$ times the overlap $2^{-\Delta}$ of $\ket{0,0,0,0}$ with $n-n'$ copies of $A_U$. So $\eta^2\le2^{2\Delta}F(T^{\oplus n},U^{\oplus n})$, and Proposition~\ref{interpolation} and Theorem~\ref{fidelity}(a) give
\[
 P_nF_n^3\le2^{6\Delta-n\rho/3584} .
\]
If $P_nF_n$ is not exponentially small, neither is $P_nF_n^3\ge(P_nF_n)^3$, and $6m(1-r)\ge\rho/3584$. Rates above one are excluded by the rank of a single party: $F_n\le2^{m(n-n')}$ for $n'>n$.
\end{proof}

\subsection{Iterated canonical purification}

For a set $B$ of registers let $X_B$ be the reduced state of $X$ and $S_B(X)$ its entropy in bits. The \emph{canonical purification} $\cC_BX$ is the vector with the entries of $\sqrt{X_B}$. It has the registers of $B$ and a copy of each of them, which we list in this order. Zhao \cite[Equation~(9)]{zhao} proved $\eta(\cC_BX,\cC_BY)\ge\eta(X,Y)^2$. For states with flat spectrum there is an additional factor.

\begin{lemma}\label{purify}
If $X_B$ and $Y_B$ are multiples of projections and $g=\abs{S_B(X)-S_B(Y)}$, then
\[
 \eta(X,Y)^2\le2^{-g}\qquad\text{and}\qquad\eta(\cC_BX,\cC_BY)\ge2^{g/2}\,\eta(X,Y)^2 .
\]
\end{lemma}

\begin{proof}
Let $X_B=\Pi/r$ and $Y_B=\Pi'/r'$ with projections of the ranks $r$ and $r'$. Let $V_i$ be optimal for $\eta(X,Y)$ and $V_B$ the product of the $V_i$ with $i\in B$. The polar decompositions of $X$ and $Y$ as matrices between $B$ and the other registers give
\[
 \eta(X,Y)\le\frac{\nm{\Pi'V_B\Pi}_1}{\sqrt{rr'}}\le\frac{\min(r,r')^{1/2}\,\nm{\Pi'V_B\Pi}_2}{\sqrt{rr'}}=\frac{\nm{\Pi'V_B\Pi}_2}{\max(r,r')^{1/2}} .
\]
Since $\nm{\Pi'V_B\Pi}_2^2\le\min(r,r')$, the first inequality follows. Use $V_i$ for the registers of $B$ and its complex conjugate for the copies. The overlap of $\cC_BX$ and $\cC_BY$ is then $\nm{\Pi'V_B\Pi}_2^2/\sqrt{rr'}\ge\eta(X,Y)^2\max(r,r')/\sqrt{rr'}$.
\end{proof}

We start with $X_0=A_T$ and purify three times, $X_{j+1}=\cC_{B_j}X_j$, with the sets $B_0,B_1,B_2$ of Table~\ref{cuts}. Then we compare the entropies of a last set $A$ of registers of $X_3$.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llllll@{}}
\toprule
$h$ & $B_0$ & $B_1$ & $B_2$ & $A$ & entropies\\
\midrule
$x^2+x+1$ & $1,2,4$ & $2,3,4,6$ & $1,2,3,4,6,7$ & $1,4,5,6,8,9$ & $m,\ 2m,\ 2m,\ 6m-8b$\\
$x^3+x+1$ & $1,3,4$ & $1,2,4,5,6$ & $1,2,3,5,6,7,8,9$ & $1,4,5,7,10,11,13,16$ & $m,\ m,\ 2m,\ 8m-6b$\\
$x^3+x^2+1$ & $1,2,3$ & $1,2,3,4,6$ & $1,2,3,4,7,8,9,10$ & $1,4,5,8,9,11,14,15$ & $m,\ m,\ 2m,\ 8m-6b$\\
$x^4+x+1$ & $2,3,4$ & $1,2,4,6$ & $1,2,3,5,8$ & $2,3,4,6,10$ & $m,\ 2m,\ 3m,\ 5m-8b$\\
$x^4+x^3+1$ & $2,3,4$ & $1,3,4,5$ & $1,2,3,5,8$ & $2,3,4,6,10$ & $m,\ 2m,\ 3m,\ 5m-8b$\\
$x^4+x^3+x^2+x+1$ & $2,3,4$ & $2,3,4,5$ & $1,4,6,7,8$ & $2,4,6,8,10$ & $m,\ 2m,\ 3m,\ 5m-8b$\\
\bottomrule
\end{tabular}
\caption{Registers for three purifications of $A_T$ and a last cut, and the entropies of $B_0$, $B_1$, $B_2$ and $A$. Here $T$ is any admissible matrix, $m$ is its size and $b=b_{h,1}(T)$.}\label{cuts}
\end{table}

\begin{lemma}\label{entropies}
All reduced states in this construction are multiples of projections, and their entropies are those of Table~\ref{cuts}, for every admissible matrix $T$.
\end{lemma}

\begin{proof}
Each $X_j$ is a uniform superposition over a binary linear code $W$. For such a state let $W^B$ be the projection of $W$ to $B$ and $W_B$ the space of the projections of those words that vanish outside $B$. The entry of $X_B$ at $(u,u')$ counts common completions of $u$ and $u'$. It is a positive constant if $u\in W^B$ and $u+u'\in W_B$, and zero otherwise. So $X_B$ is a multiple of a projection, $S_B=\dim W^B+\dim W^{B^c}-\dim W$, where $B^c$ is the complement, and $\cC_BX$ is the uniform superposition over $\{(u,u+u'):u\in W^B,\ u'\in W_B\}$.

The code of $A_T$ is generated by the matrix $\left(\begin{smallmatrix}1&0&1&1\\0&1&1&x\end{smallmatrix}\right)$ over $\F_2[x]$ with $x$ acting as $T$, one free input in $\F_2^m$ for each row. The Smith forms of the columns in $B$ and in $B^c$ give generators of the next code in the same form, as long as their nonzero invariant factors are $1$. This is the case for the three purifications in all six rows. At the last cut the two Smith forms have full rank. Their only invariant factors that are not invertible at every admissible $T$ are $h$ and, for degree two, a second $h$ on each side. An invariant factor $h$ lowers the dimension of the projection by $\dim\ker h(T)=\deg(h)\,b_{h,1}(T)$. The loss for the two sides together is $8b$, $6b$ and $8b$ for the degrees two, three and four. The program \texttt{checks/purification.py} carries out these reductions of matrices with at most eight rows in exact arithmetic over $\F_2[x]$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{all} and~\ref{fidelity}(b)]
Let $s_0m,s_1m,s_2m$ and $am-8c_hb$ be the entropies for $h$. In all cases $4s_0+2s_1+s_2=16-a$ and $\kappa_h=2+a/4$. Let $X$ be $n$ copies of $A_T$ and $Y$ be $n'$ copies of $A_U$, and put $\Delta=nm-n'm'$ and $\beta=n'b_{h,1}(U)-n\,b_{h,1}(T)$. Suppose $\Delta\ge0$. The entropies of $X$ and $Y$ differ by $s_j\Delta$ for the three purifications and by $a\Delta+8c_h\beta$ for the last cut. Three applications of Lemma~\ref{purify} and the first inequality of the lemma for the last cut give
\[
 2^{-\abs{a\Delta+8c_h\beta}/2}\ge2^{(4s_0+2s_1+s_2)\Delta/2}\,\eta(X,Y)^8,
\]
that is,
\begin{equation}\label{etabound}
 -\log_2\eta(X,Y)^2\ge\tfrac18\bigl((16-a)\Delta+\abs{a\Delta+8c_h\beta}\bigr).
\end{equation}
If $n=n'$ and $m=m'$, the right side is $c_h\abs\beta$. This is the bound in Theorem~\ref{fidelity}(b), and Proposition~\ref{clifford} gives the case of equality. In general Proposition~\ref{interpolation} gives
\[
 \log_2(PF^3)\le4\Delta+\log_2\eta(X,Y)^2\le\min\bigl\{2\Delta-c_h\beta,\ \kappa_h\Delta+c_h\beta\bigr\}.
\]
Let $r$ be achievable and $n'=\lfloor rn\rfloor$. As before $r\le m/m'$, so $\Delta\ge0$, and along a subsequence the right side divided by $n$ has a limit that is not negative. This is $2(m-rm')\ge c_h(r\,b_{h,1}(U)-b_{h,1}(T))$ and $\kappa_h(m-rm')\ge c_h(b_{h,1}(T)-r\,b_{h,1}(U))$. These are the two bounds of Theorem~\ref{all}. For $c_h=1$ the first one is the first fraction in \eqref{rateformula}.
\end{proof}

\sect{Local dimension eight}\label{sec:eight}

For $m=3$ there are two classes, with the characteristic polynomials $x^3+x+1$ and $x^3+x^2+1$, and $\rho=1$. Theorem~\ref{fidelity}(a) gives $F\ge\frac12$, and parts (a) and (b) give $2^{-n}\le F(T^{\oplus n},U^{\oplus n})\le2^{-3n/4}$ for $n$ copies. To prove $F\le\frac12$ for one copy we use a semidefinite relaxation.

Let $u_i$ be the vector with the entries of $V_i/\sqrt8$, and consider the projection onto $u_1\otimes u_2\otimes u_3\otimes u_4\otimes u_4$, with party $4$ taken twice. The fidelity is a linear function of it. We average over the stabilizers of the two states, the group $SL_2(\F_8)$ on each side, complex conjugation and the symmetries of the pair. The mean is described by $11430$ real numbers. They satisfy linear conditions, because each $V_i$ is unitary and the two copies of party $4$ can be exchanged, and all partial transposes of the mean are positive semidefinite. Under these conditions alone the maximum of the fidelity is $\frac12$. The optimal point belongs to Clifford unitaries and is known exactly, and so are the spaces of zero vectors that an optimal dual solution needs. The dual solution itself is numerical. All its rounding errors are bounded, with a margin of more than a factor of $200$, under the assumption that the computer follows the IEEE standard and the numerical libraries use the usual algorithms. Appendix~\ref{app:eight} contains the full argument, and the programs are in the archive \cite{archive}.

With Proposition~\ref{interpolation} we get $PF^3\le\frac12$ for every protocol on one copy. The rates satisfy $R_\st=\frac56\le R\le\frac89$ in both directions. So if there is a better protocol than the exact conversion of six copies into five, it is not a stabilizer protocol.

\sect{Open questions}\label{sec:open}

\begin{enumerate}
\item Is $R(T\to U)=R_\st(T\to U)$ for all pairs? The first open case is local dimension eight.
\item Is $F(T,U)=2^{-\rho}$ for all pairs? This holds if one of the unitaries is Clifford, and in the cases of Theorem~\ref{fidelity}(b) and (c). Two copies of the pair with $m=3$ are open.
\item Are there cuts as in Table~\ref{cuts} for polynomials of higher degree, or for the counts with $e\ge2$?
\item The arguments of Section~\ref{sec:conversions} use little about the number two. What are the conversions for qudits of odd prime dimension, and for perfect stabilizer states of more than four parties?
\end{enumerate}

\sect{Origin, checks and use of AI}\label{sec:origin}

Diao \cite{diao} and Rudd \cite{rudd} bound the fidelity of inequivalent perfect stabilizer states, and the best bound was left open. Mohan Kolli chose this problem, asked for a stronger result and then for one short paper in place of two long drafts. The theorems, proofs, programs and text were produced by AI systems under this direction: Claude (Anthropic) and, for an earlier version, its revision and the reductions behind Lemma~\ref{entropies}, also Codex (OpenAI). Theorem~\ref{main} was found while the two drafts were merged. It replaces several special protocols in them.

No person has checked the proofs, and nothing is verified in a proof assistant. The paper relies on these published theorems: \eqref{rho}, the theorem of S\'a and Thompson, and, only for the constants $3584$ and $21504$, the inverse theorem in the form of \cite{bdh}. Theorem~\ref{fidelity}(c) is computer-assisted, and Lemma~\ref{entropies} uses a short computation with polynomials. Programs also test the following. A separate AI session derived every proof again, except that of Theorem~\ref{fidelity}(c), and simulated the protocol for all outcomes in small cases. The matrices of Lemma~\ref{solve} were constructed for all pairs of classes up to size six that satisfy condition (iii). The counting step in the proof of Theorem~\ref{main} was checked for all pairs up to size ten. Lemma~\ref{pencil} was checked for a random matrix of every class up to size six. Proposition~\ref{converse} was tested on $3300$ products of stabilizer matrices, among which two of its three bounds are attained. All programs are in the archive \cite{archive} with their recorded output, except those of the separate session and the second program mentioned in Appendix~\ref{app:eight}.

\appendix
\sect{The exact value in local dimension eight}\label{app:eight}

Let $T$ and $U$ be the companion matrices of $x^3+x+1$ and $x^3+x^2+1$, and write $A=A_T$ and $B=A_U$. We prove Theorem~\ref{fidelity}(c).

By Proposition~\ref{clifford} the value $\frac12$ is reached by Clifford unitaries. We prove the upper bound. The proof is computer-assisted. This appendix describes what is computed and why the result implies the theorem. The programs and the numerical data are in the archive \cite{archive}. The symbols $\alpha$, $\eta$, $\kappa_b$ and $c_b$ have a new meaning here.

For $A$ we identify $\F_2^3$ with the field $\F_8$ such that $T$ is the multiplication by a root of the first polynomial. For $B$ we use another identification, for which $U$ is the multiplication by a root of the second one.

\subsect{A semidefinite relaxation}\label{sec:relaxation}

For unitaries $V_1,\dots,V_4$ on $\C^8$ let $u_i\in\C^8\otimes\C^8$ be the vector with the entries of $V_i/\sqrt8$. Its norm is $1$. We call the two factors the output and the input half. The state $B$ belongs to the output halves and $A$ to the input halves. We use party $4$ twice and consider the projection
\[
 \Gamma=\ket r\bra r,\qquad r=u_1\otimes u_2\otimes u_3\otimes u_4\otimes u_4,
\]
on five registers $1,2,3,4,4'$. The fidelity $\abs{\bra BV_1\otimes\dots\otimes V_4\ket A}^2$ is a linear function of the partial trace of $\Gamma$ over register $4'$. The second copy of party $4$ is not needed to express the fidelity, but it gives more conditions.

The following operations map products of unitaries to products of unitaries and do not change the fidelity.
\begin{enumerate}
\item[(a)] Multiplication by the stabilizer group of $B$ on the output halves and by that of $A$ on the input halves, with the same Pauli operator at the registers $4$ and $4'$.
\item[(b)] Multiplication by the Clifford unitaries that realize the group $SL_2(\F_8)$ and fix $B$ on the output side, and independently by those that fix $A$ on the input side.
\item[(c)] Complex conjugation of all $V_i$. The vectors $A$ and $B$ are real.
\item[(d)] Exchange of the registers $4$ and $4'$.
\item[(e)] The cyclic permutation of the parties $1$, $2$, $3$, combined with a rescaling of party $4$ and with a power of the Frobenius automorphism of $\F_8$ on each side, such that $A$ and $B$ are fixed.
\item[(f)] Transposition of all $V_i$, combined with the exchange of the parties $1$ and $2$, a rescaling of party $4$ and a power of the Frobenius automorphism. Transposition exchanges the roles of $A$ and $B$, and so does the exchange of the parties: the exchange of parties $1$ and $2$ replaces $T$ by a matrix similar to $T^{-1}$, whose characteristic polynomial is $x^3+x^2+1$ if that of $T$ is $x^3+x+1$.
\end{enumerate}
So we may replace $\Gamma$ by its mean $\bar\Gamma$ over the finite group that these operations generate. We expand $\bar\Gamma$ in Hermitian Pauli operators $P_v$. The invariance under (a) leaves on each side only the tensor products $P_{v_1}\otimes P_{v_2}\otimes P_{v_3}\otimes P_{v_4}\otimes P_{v_4'}$ for which $(v_1,v_2,v_3,v_4+v_4')$ is a label of the stabilizer group. These are $64^3$ on each side. Under (b) they form, up to signs, $585$ orbits on each side, and no orbit sum is zero. We number them by $0,\dots,584$, where $0$ is the orbit of the identity. So $\bar\Gamma$ is given by real numbers $x(k,l)$ with $0\le k,l\le584$, the coefficients with respect to the products of normalized orbit sums, where the sum over an orbit of $n_k$ elements is divided by $\sqrt{n_k}$. If the operators of an orbit contain an odd number of factors $Y$, the sum is also multiplied by $-i$, so that it is a real matrix. By (c), $x(k,l)=0$ if exactly one of the two orbits is of this kind. The projection $\Gamma$ is a product over the registers, and since the $V_i$ are unitary, each half of a register alone is in the maximally mixed state. So the expectation value of a product of Pauli operators vanishes if at some register it is trivial on exactly one of the two halves. Hence $x(k,l)=0$ for such pairs. Together with (c) to (f) this leaves $11430$ independent numbers. We write $\nm x$ for the Euclidean norm of the whole array $(x(k,l))_{k,l}$.

These numbers satisfy the following conditions. The coefficient $x(0,0)$ of the identity has the value for a state of trace one, which we normalize to $1$. The vector $u_4\otimes u_4$ is symmetric, so $\bar\Gamma$ does not change if it is multiplied from one side by the exchange of the registers $4$ and $4'$. This is a linear condition. Let $\mathcal W$ be the space of all real arrays $x$ that vanish at the places just described, have the symmetries (c) to (f) and satisfy this condition, and let $\mathcal W_0$ be the subspace with $x(0,0)=0$. Finally, for each set $Z$ of registers the partial transpose $\Gamma_Z(x)$ of $\bar\Gamma$ on these registers is positive semidefinite, because it is a mean of projections onto product vectors. Up to complements there are $16$ sets, and up to the symmetries (d), (e), (f) there remain six,
\[
 \emptyset,\quad\{4,4'\},\quad\{4'\},\quad\{3\},\quad\{3,4'\},\quad\{3,4,4'\}.
\]
In a suitable basis the matrices $\Gamma_Z(x)$ are direct sums of real symmetric blocks of size at most $225$. We used these small blocks only to find the certificate. The proof uses a coarser splitting that is known exactly. It comes from the operators in (a). On each side they have the labels $(w_1,w_2,w_3,w_4,w_4)$ with $w$ in the label space $\Lambda$ of the state, and two of them commute if and only if $\omega_4(w,w')=0$, because party $4$ occurs twice. So the operators with $w_4=0$ commute with all of them. Their labels form a space of dimension $6$. Modulo this space the operators generate all operators on three qubits. Hence each joint eigenspace of the operators with $w_4=0$, of dimension $2^{15-6}$, is a tensor product of a space of dimension $8$, on which the operators in (a) act, and a space of dimension $64$. Everything that commutes with the operators in (a) acts on the second factor only. On both sides together this gives matrices of size $64\cdot64=4096$, the \emph{sectors}. The matrix $\Gamma_Z(x)$ is also invariant under the unitaries in (b), with the complex conjugates at the registers in $Z$. Under this group the $64$ joint eigenspaces of a side form two orbits, of the sizes $1$ and $63$ if $3\notin Z$, and $36$ and $28$ if $3\in Z$. So up to unitary equivalence there are four sectors for each $Z$, and $24$ for the six sets. Partial transposition changes a product of Pauli operators only by a sign, and conjugation by it does not see the sign. So $\Gamma_Z(x)$ also commutes with the operators in (a) and splits in the same way. The factor of dimension $64$ is realized by fixing also the eigenvalues of a maximal commuting set of characters in (a). In the basis of sums of computational basis vectors, with signs, over the shifts with $w_4=0$, the matrices are real. We write $\Gamma_b(x)$ for these matrices of size $4096$. Let $F(x)$ be the linear function on $\mathcal W$ that gives the fidelity. We show that $F(x)\le\frac12$ for all $x\in\mathcal W$ with $x(0,0)=1$ and $\Gamma_b(x)\ge0$ for all $b$.

\subsect{How the optimum is certified}

The proof of Proposition~\ref{clifford} gives Clifford unitaries with fidelity $\frac12$. Here $U=T+wf$ with the column $w=(0,1,1)^\tp$ and the row $f=(0,0,1)$, so they are
\[
 V_1=V_3=1,\qquad V_2=e^{-i\pi Z/4},\qquad V_4=e^{-i\pi X/4},\qquad Z\ket y=(-1)^{fy}\ket y,\quad X\ket y=\ket{y+w}.
\]
Let $x_*$ be the vector that belongs to these unitaries. A Clifford unitary maps Pauli operators to Pauli operators up to a sign. So $x_*(k,l)$ is an integer divided by $\sqrt{n_kn_l}$, where $n_k$ and $n_l$ are the sizes of the two orbits, and $x_*$ is known exactly.

\begin{lemma}\label{dual}
Let $Y_b$ be real matrices with $\Gamma_b(x_*)Y_b=0$ for all $b$ in a finite list, in which the same sector may occur several times. Let $s_b$ be real symmetric matrices with $s_b\ge\alpha$ for a number $\alpha>0$. Let $\kappa_b>0$ and $c_b>0$, and put $C_b(u)=\kappa_bY_b^\tp\Gamma_b(u)Y_b$ for $u\in\mathcal W$. Let $\nm\cdot_2$ be the Hilbert--Schmidt norm. Suppose that for some $\sigma>0$ and $\eta\ge0$ all $u\in\mathcal W_0$ satisfy
\begin{align}
 \sum_bc_b^2\,\nm{C_b(u)}_2^2&\ge\sigma^2\nm u^2,\label{curv}\\
 \Bigl|F(u)+\sum_bc_b\tr(s_bC_b(u))\Bigr|&\le\eta\,\nm u.\label{resid}
\end{align}
Then $F(x)\le F(x_*)-(\alpha\sigma-\eta)\nm{x-x_*}$ for all $x\in\mathcal W$ with $x(0,0)=1$ and $\Gamma_b(x)\ge0$ for all $b$.
\end{lemma}

\begin{proof}
Let $u=x-x_*\in\mathcal W_0$. Then $C_b(u)=C_b(x)\ge0$, because $\Gamma_b(x_*)Y_b=0$. So
\[
 \sum_bc_b\tr(s_bC_b(u))\ge\alpha\sum_bc_b\tr C_b(u)\ge\alpha\sum_bc_b\nm{C_b(u)}_2\ge\alpha\Bigl(\sum_bc_b^2\nm{C_b(u)}_2^2\Bigr)^{1/2}\ge\alpha\sigma\nm u,
\]
and \eqref{resid} gives $F(x)-F(x_*)=F(u)\le\eta\nm u-\alpha\sigma\nm u$.
\end{proof}

So Theorem~\ref{fidelity}(c) follows if we find $Y_b$ and $s_b$ with $\eta<\alpha\sigma$. We found them numerically with a semidefinite program. The matrices $s_b$ are dual variables, and the columns of $Y_b$ span spaces of zero vectors of $\Gamma_b(x_*)$.

\subsect{Rounding errors}\label{sec:rounding}

A zero vector of $\Gamma_b(x_*)$ has to be exact, because a small nonzero eigenvalue would destroy the conclusion $C_b(u)=C_b(x)$. The other steps leave a large margin.

\paragraph{Exact data.}
Each Clifford unitary that occurs is a multiple of a matrix with the entries $0,\pm1,\pm i$. Its action on Pauli operators, with all signs, is computed with these integer matrices. Orbits, classes, symmetries and $x_*$ are integer data. In each of the $24$ sectors $\Gamma_b(x_*)$ is a positive multiple of an integer matrix $M_b$, which is computed exactly. The statements that $F(x_*)=\frac12$ and that $x_*\in\mathcal W$ are checked in integers.

\paragraph{Conventions.}
Let $\mathbf u=2^{-53}$ and $\gamma_n=n\mathbf u/(1-n\mathbf u)$. We write $\nm\cdot$ for the operator norm of a matrix and $\nm\cdot_2$ for the Hilbert--Schmidt norm. A computed product of matrices with inner dimension $n$ satisfies
\begin{equation}\label{product}
 \nm{\mathrm{fl}(AB)-AB}_2\le\gamma_n\nm A_2\nm B_2 .
\end{equation}
This holds for inner products summed in any order, but not for fast algorithms of the type of Strassen. Symmetric matrices are proved positive with the following criterion of Rump \cite{rump}. If the computed Cholesky factorization of $G-c$ for a symmetric matrix $G$ of size $n$ runs to completion and $c\ge\frac{\gamma_{n+1}}{1-\gamma_{n+1}}\tr G$, then $G\ge0$. We use $c=2\gamma_{n+3}\tr G$.

\paragraph{Zero vectors and gaps.}
For each $M=M_b$ the program finds explicit integer vectors and checks in integers that $M$ maps them to zero. They are linearly independent, because some of their rows form a diagonal matrix without zeros on the diagonal. So the nullity of $M$ is at least their number $k$. Let $w_1\le w_2\le\dots$ and $V$ be the computed eigenvalues and eigenvectors, $R=MV-V\operatorname{diag}(w)$ and $E=V^\tp V-1$ with $\nm E<1$. If $V=U_0H_0$ is the polar decomposition, then $\nm{V-U_0}=\nm{H_0-1}\le\nm{H_0^2-1}=\nm E$. So $U_0^\tp MU_0$ differs from $\operatorname{diag}(w)$ by at most $\nm R+(\nm M+\max_j\abs{w_j})\nm E$, and by Weyl's inequality
\begin{equation}\label{weyl}
 \abs{\lambda_j(M)-w_j}\le\epsilon=\nm R_2+\bigl(\nm M+\max\nolimits_j\abs{w_j}\bigr)\nm E_2\qquad\text{for all }j.
\end{equation}
The errors in the computation of $R$ and $E$ are bounded by \eqref{product} and added to $\epsilon$. In all cases $w_{k+1}>\epsilon$. So the nullity is exactly $k$, $M$ has no negative eigenvalue, and its smallest nonzero eigenvalue $\lambda_+(M)$ is at least $w_{k+1}-\epsilon$. This is at least $1.37\cdot10^{-7}$ times the largest eigenvalue.

\paragraph{Test vectors.}
The numerical zero vectors are rounded to a matrix $\tilde Y_b$ whose entries are integers divided by $2^{52}$. Let $Y_b$ be its projection to the exact zero space of $M_b$. Lemma~\ref{dual} is applied to $Y_b$. We have
\begin{equation}\label{delta}
 \nm{\tilde Y_b-Y_b}_2\le\delta_b=\frac{\nm{M_b\tilde Y_b}_2}{\lambda_+(M_b)},
\end{equation}
where $M_b\tilde Y_b$ is computed in integers. For two matrices with $\nm{\tilde Y-Y}_2\le\delta$ and a symmetric matrix $G$,
\[
 \nm{\tilde Y^\tp G\tilde Y-Y^\tp GY}_2\le(2\delta\nm{\tilde Y}+\delta^2)\,\nm G_2 .
\]
Here $G=\Gamma_b(u)$, and $\nm{\Gamma_b(u)}_2\le4096\,\nm u/\sqrt{\mu_1\mu_2}$, where $\mu_1$ and $\mu_2$ are the numbers of eigenspaces in the two orbits that belong to the sector. This follows from the orthogonality of the orbit sums. So the replacement of $\tilde Y_b$ by $Y_b$ changes $c_bC_b(u)$ by at most $e_b\nm u$ with
\begin{equation}\label{eb}
 e_b=c_b\kappa_b\,\frac{4096}{\sqrt{\mu_1\mu_2}}\,\bigl(2\delta_b\nm{\tilde Y_b}+\delta_b^2\bigr).
\end{equation}
We add $\sum_b\nm{s_b}_2\,e_b$ to $\eta$ and subtract $(\sum_be_b^2)^{1/2}$ from $\sigma$. The rounding of the numerical zero vectors to $\tilde Y_b$ is treated in the same way.

\paragraph{The exchange condition.}
Let $\mathcal V$ be the space of all arrays that vanish at the places described in Section~\ref{sec:relaxation} and have the symmetries (c) to (f), with coordinates in $\mathbb R^{11430}$ scaled such that the Euclidean norm is $\nm x$. Multiplication by the exchange of the registers $4$ and $4'$ from one side is an orthogonal map $S$ on all arrays. It does not preserve $\mathcal V$. Let $H$ be its compression to $\mathcal V$, that is, $S$ followed by the orthogonal projection to $\mathcal V$. Then $H$ is symmetric, because $S$ is, and $Hu=u$ for all $u\in\mathcal W$, because $Su=u$. The entries of $H$ are sums of at most $12$ products of integers divided by square roots of integers. With the matrices $L_1$ and $L_2$ of the exchange in the normalized orbit sums of the two sides, the computed matrix has an error of at most $\epsilon_H=\gamma_{40}\nm{L_1}_2\nm{L_2}_2$.

\paragraph{The bound \eqref{resid}.}
Let $v\in\mathbb R^{11430}$ be the computed coefficients of the linear function $F+\sum_bc_b\tr(s_bC_b(\cdot))$. For $u\in\mathcal W_0$ we may subtract $\langle y,(1-H)u\rangle=0$ with any fixed vector $y$ and ignore the coordinate of $u(0,0)=0$. So $\eta$ is the norm of $v-(1-H)y$ without this coordinate, plus $\epsilon_H\nm y$, plus the rounding errors in $v$ and in this step, plus $\sum_b\nm{s_b}_2\,e_b$. The vector $y$ comes from a least squares problem and needs no proof.

\paragraph{The bound \eqref{curv}.}
Consider the quadratic form
\begin{equation}\label{form}
 \sum_bc_b^2\,\nm{C_b(u)}_2^2+20\,\nm{(1-H)u}^2+20\,u(0,0)^2
\end{equation}
on all of $\mathbb R^{11430}$. The additional terms vanish on $\mathcal W_0$. Let $G$ be its computed matrix and $\epsilon_G$ the bound for the error of $G$ that follows from \eqref{product} and $\epsilon_H$. The Cholesky factorization of $G-0.02-\epsilon_G-2\gamma_{n+3}\tr G$ with $n=11430$ runs to completion. So the form \eqref{form}, with the computed rows of $C_b$, is at least $0.02\,\nm u^2$. By the triangle inequality \eqref{curv} holds with $\sigma=\sqrt{0.02}-\epsilon_r-(\sum_be_b^2)^{1/2}$, where $\epsilon_r$ bounds the rounding errors of the rows. The condition $s_b\ge\alpha$ is proved by the same criterion. No numerical basis of $\mathcal W$ is used. In the recorded run $\epsilon_G\le2\cdot10^{-7}$, the shift from Rump's criterion is $1.2\cdot10^{-6}$, and the sum $\sum_b\nm{s_b}_2\,e_b$ from \eqref{eb} is about $1.6\cdot10^{-7}$ and is the main part of $\eta$.

The result is
\begin{equation}\label{numbers}
 \alpha\ge3.43\cdot10^{-4},\qquad\sigma\ge0.141,\qquad\alpha\sigma\ge4.8\cdot10^{-5},\qquad\eta\le2\cdot10^{-7}.
\end{equation}
So $\eta<\alpha\sigma$ holds with a factor of more than $200$ to spare, and Theorem~\ref{fidelity}(c) is proved. With the bounds for $\alpha$, $\sigma$ and $\eta$ in \eqref{numbers} we also get $\alpha\sigma-\eta\ge4.8\cdot10^{-5}$. So every set of unitaries whose vector $x$ has the distance $\delta$ from $x_*$ has fidelity at most $\frac12-4.8\cdot10^{-5}\,\delta$. In particular all optimal unitaries have the same averaged vector $x_*$. We do not claim that they are equivalent to each other.

The error bounds assume that the arithmetic of the machine follows the IEEE standard without overflow or underflow, that the numerical libraries are correct and compute matrix products by inner products and Cholesky factorizations by the usual algorithm, and that the programs do what they are meant to do. A second program, written only from the definitions in this appendix and not included in the archive, gives the same orbits, signs, classes, exchange matrices and $x_*$. As a further test the programs compute $x$ for products of unitaries that are not Clifford and confirm the fidelity, the linear conditions and the final inequality.

{\footnotesize\raggedright

}
\end{document}